\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,xcolor}
\usepackage{hyperref}
\definecolor{ink}{HTML}{163B50}
\definecolor{accent}{HTML}{16645F}
\hypersetup{colorlinks=true,linkcolor=ink,urlcolor=accent,citecolor=accent,
 pdftitle={A Nine-Player Game without a von Neumann--Morgenstern Stable Set},pdfauthor={Atsuhito Doi}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Dom}{\operatorname{Dom}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\cs}[1]{\mathsf{#1}}
\newcommand{\hd}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\vv}{\widehat v}

\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\color{accent}PREPRINT\quad / \quad 14 DECEMBER 2026}
\par\medskip
\noindent{\LARGE\bfseries\color{ink}A Nine-Player Game without a\\[4pt]
von Neumann--Morgenstern Stable Set\par}
\smallskip
\noindent{\large\bfseries Atsuhito Doi}\quad {\small Independent Researcher}\par
\begin{abstract}
\noindent
We construct a superadditive nine-player transferable utility game with a nonempty core and no von Neumann--Morgenstern stable set. Inspired by Lucas's ten-player example, our construction uses three disjoint pairs and a group of three players. The latter retains the two degrees of freedom provided by two disjoint pairs in Lucas's construction. One player receives the difference of two transfers in addition to a fixed endowment. We identify two families of imputations that every stable set must contain and use them to classify which members of a putative stable set can dominate points in three other families. This classification makes internal and external stability incompatible.
\par\smallskip\noindent\textit{AI disclosure.} OpenAI's ChatGPT proposed the nine-player counterexample and its proof, and drafted the English manuscript. The author selected the problem, examined the argument step by step, and identified points requiring further justification.
\end{abstract}

\section{Introduction}
A stable set in the sense of von Neumann and Morgenstern \cite{vnm} is a collection of imputations that are mutually undominated and collectively dominate every imputation outside the collection. Lucas \cite{lucas68,lucas69} showed that such a collection need not exist, using a ten-player game. Matsumoto and Minegishi \cite{mm} recorded the existence question for five through nine players as open. We address the nine-player case.

A game with characteristic function \(g\) is \emph{superadditive} if \(g(S\cup T)\ge g(S)+g(T)\) for all disjoint coalitions \(S,T\).

\begin{theorem}\label{thm}
There exists a superadditive transferable utility game on nine players with a nonempty core and no von Neumann--Morgenstern stable set.
\end{theorem}

Lucas's example assigns fixed totals to five disjoint pairs on the part of the imputation set relevant to the proof. Here three players divide a total of two as
\[
                 (1-p,\ 1+p-q,\ q).
\]
The middle player receives \(p\) from the first and passes \(q\) to the third. The group retains two degrees of freedom with one fewer player. It also allows the two transfers to offset each other. A coalition containing the first two players of this group will rule out the resulting unwanted dominators (Lemma~\ref{lem:three}(a)).

The proof isolates three families of imputations. Any member of a proposed stable set that dominates a point in one family must come from the next family. Both auxiliary payoffs increase strictly under dominance, so the cycle concerns families and cannot be a cycle of individual imputations. Section~\ref{sec:end} explains why this still implies nonexistence. The construction does not address games with five through eight players.

\newpage
\section{The game and its imputation set}\label{sec:game}
Let \(N=\{1,\ldots,9\}\). We denote a coalition by listing its members in increasing order without separators. For example, \(\cs{1257}=\{1,2,5,7\}\) and \(v(\cs{1257})=v(\{1,2,5,7\})\). For every coalition \(S\subseteq N\), write \(x(S)=\sum_{j\in S}x_j\). Start with the characteristic function \(v\) given by \(v(N)=11\) and the following table. All unlisted proper coalitions, including the empty set, have worth zero.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
\(S\)&\(\cs{129}\)&\(\cs{29}\)&\(\cs{34}\)&\(\cs{56}\)&\(\cs{78}\)\\
\(v(S)\)&2&1&1&4&4\\
\midrule
\(S\)&\(\cs{1257}\)&\(\cs{1357}\)&\(\cs{1579}\)&\(\cs{2457}\)&\(\cs{2357}\)\\
\(v(S)\)&4&3&2&2&3\\
\bottomrule
\end{tabular}
\end{center}
Section~\ref{sec:cover} takes the superadditive cover of this game. Until then all statements concern \(v\). Since singleton worths are zero, the imputation set is
\[
                   I=\{x\in\R^9_{\ge0}: x(N)=11\}.
\]
For \(x,y\in I\) and \(\varnothing\ne S\subseteq N\), define
\begin{equation}\label{eq:dom}
 y\succ_S x\quad\Longleftrightarrow\quad
 y(S)\le v(S)\quad\text{and}\quad y_j>x_j\ \text{for every }j\in S.
\end{equation}
Write \(y\succ x\) if some coalition witnesses this relation. A necessary condition is \(x(S)<y(S)\le v(S)\). Thus a zero-worth coalition cannot witness dominance, and efficiency rules out \(N\).

For \(A\subseteq I\), let \(\Dom(A)=\{x\in I:\exists y\in A,\ y\succ x\}\).
A set \(K\subseteq I\) is stable if it satisfies
\[
\begin{array}{@{}l@{\qquad}l@{}}
 K\cap\Dom(K)=\varnothing &\text{(internal stability)},\\[3pt]
 I\setminus K\subseteq\Dom(K) &\text{(external stability)}.
\end{array}
\]
Together these say
\begin{equation}\label{eq:stable}
 x\in K \quad\Longleftrightarrow\quad
 \text{no }y\in K\text{ dominates }x,\qquad x\in I .
\end{equation}
In particular, every stable set contains the core
\(C=\{x\in I:x(S)\ge v(S)\ \forall S\subseteq N\}\), since no imputation dominates a core point.

\subsection*{Coordinates}
Define \(H\) to be the subset of \(I\) given by
\begin{equation}\label{eq:H}
 \begin{gathered}
 x(\cs{129})=2,\qquad x(\cs{29})\ge1,\\
 x(\cs{34})=1,\qquad x(\cs{56})=x(\cs{78})=4.
 \end{gathered}
\end{equation}
The first two constraints give \(0\le x_1\le1\). Put
\(p=1-x_1,\ q=x_9,\ r=x_4,\ t=x_5,\ u=x_7\).
Solving the four equalities gives the unique representation
\begin{equation}\label{eq:X}
 X(p,q,r;t,u)=(1-p,\,1+p-q,\,1-r,\,r,\,t,\,4-t,\,u,\,4-u,\,q).
\end{equation}
The domain is \(0\le p,r\le1,\ 0\le q\le1+p,\ 0\le t,u\le4\). Indeed, \(x_2\ge0\) gives the upper bound on \(q\), and conversely these bounds imply \eqref{eq:H} and nonnegativity. Write \(z=t+u\).

\newpage
\section{Restricting the possible members of a stable set}
\begin{lemma}[Core dominance outside \(H\)]\label{lem:one}
The core is nonempty, and
\[
 \forall x\in I\setminus H\quad \exists y\in C\quad y\succ x .
\]
Consequently, every stable set \(K\) satisfies \(C\subseteq K\subseteq H\).
\end{lemma}
\begin{proof}
We first specify which partial payoff assignments can be extended to a core imputation. The five core inequalities in the upper half of the table in Section~\ref{sec:game} hold throughout \(H\). Each coalition in the lower half contains both 5 and 7 and has worth at most four. Hence
\begin{equation}\label{eq:extension}
        X(p,q,r;t,u)\in H,\quad t+u\ge4
        \quad\Longrightarrow\quad X(p,q,r;t,u)\in C .
\end{equation}
In particular \(X(0,0,0;4,4)\in C\). We will use two consequences.
\begin{itemize}
\item Any admissible assignment to players \(1,2,9\) and \(3,4\) extends to the core by setting \(t=u=4\). For \(1,2,9\), admissibility means nonnegative payoffs summing to two with the first payoff at most one. For \(3,4\), any nonnegative split of one works.
\item Any nonnegative split of four on \(\cs{56}\) extends by taking \(u=4\) and \(p=q=r=0\). For a prescribed split on \(\cs{78}\), take \(t=4\) and \(p=q=r=0\).
\end{itemize}
Fix an arbitrary \(x\in I\setminus H\). We construct a core imputation \(y\) that may depend on \(x\). Only members of the witnessing coalition must gain.

\hd{A deficient pair.}
Suppose \(x(S)<v(S)\) for at least one \(S\in\bigl\{\cs{34},\cs{56},\cs{78},\cs{29}\bigr\}\). Choose any such \(S\), even if several qualify. For each \(j\in S\) set
\[
                    y_j=x_j+\frac{v(S)-x(S)}{2}.
\]
Both members gain strictly, and \(y(S)=v(S)\). The extension rules above apply directly to the first three pairs, using \(p=q=0\) for \(\cs{34}\). For \(\cs{29}\), the new pair receives one, so assign \(y_1=1\) and use \(r=0,\ t=u=4\). In every case \(y\in C\) and \(y\succ_S x\).

\hd{No deficient pair.}
Now \(x(\cs{29})\ge1\), and the other three pairs receive at least \(1,4,4\), respectively. Since \(\cs{129},\cs{34},\cs{56},\cs{78}\) partition \(N\),
\[
 x(\cs{129})=11-x(\cs{34})-x(\cs{56})-x(\cs{78})\le2.
\]
Equality would force all three pair bounds to bind, giving \(x\in H\). Thus
\[
        0<\delta=2-x(\cs{129})=2-x_1-x(\cs{29})\le1-x_1.
\]
Give each \(j\in\cs{129}\) the payoff \(y_j=x_j+\delta/3\). Then \(y(\cs{129})=2\) and \(y_1<x_1+\delta\le1\), so this assignment extends by \(r=0,\ t=u=4\). We obtain \(y\in C\) and \(y\succ_{\cs{129}}x\).

Thus \(I\setminus H\subseteq\Dom(C)\). Since \(C\subseteq K\), internal stability excludes every such \(x\) from \(K\).
\end{proof}

\newpage
\subsection{Two families that every stable set must contain}
For a target \(x\in H\), only the five coalitions in the lower half of the table in Section~\ref{sec:game} can witness dominance. For \(X=X(p,q,r;t,u)\), write \(S\setminus\cs{57}=\{i,j\}\) with \(i<j\). The table gives their payoffs and the difference \(X(S)-v(S)\).
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
\(S\)&\((i,j)\)&\((X_i,X_j)\)&\(X(S)-v(S)\)\\
\midrule
\(\cs{1257}\) & \((1,2)\) & \((1-p,\ 1+p-q)\) & \(z-2-q\)\\
\(\cs{1357}\) & \((1,3)\) & \((1-p,\ 1-r)\) & \(z-1-p-r\)\\
\(\cs{1579}\) & \((1,9)\) & \((1-p,\ q)\) & \(z-1-p+q\)\\
\(\cs{2457}\) & \((2,4)\) & \((1+p-q,\ r)\) & \(z-1+p-q+r\)\\
\(\cs{2357}\) & \((2,3)\) & \((1+p-q,\ 1-r)\) & \(z-1+p-q-r\)\\
\bottomrule
\end{tabular}
\end{center}
For a fixed \(S\), a target must have a strictly negative difference, while a dominator must have a nonpositive difference. A zero difference therefore rules out being dominated through \(S\) but permits dominating another point through \(S\).

\begin{lemma}[Forced membership]\label{lem:two}
For \(0\le d\le1\), \(t,u\ge0\), and \(t+u=1+d\), put
\[
 B_2(d;t,u)=X(0,d,0;t,u),\qquad B_3(d;t,u)=X(0,0,d;t,u).
\]
Let \(\B\) be the union of these two families. No point in \(H\) dominates any point in \(\B\). In particular, \(\B\subseteq K\) for every stable set \(K\).
\end{lemma}
\begin{proof}
For fixed \(d,t,u\), let \(x^{(j)}=B_j(d;t,u)\) for \(j=2,3\). Substitution gives
\[
\begin{array}{@{}ccc@{}}
 \toprule
 S & x^{(2)}(S)-v(S)&x^{(3)}(S)-v(S)\\
 \midrule
 \cs{1257}&-1&d-1\\
 \cs{1357}&d&0\\
 \cs{1579}&2d&d\\
 \cs{2457}&0&2d\\
 \cs{2357}&0&0\\
 \bottomrule
\end{array}
\]
Only \(\cs{1257}\) can have a negative entry. Both targets pay player 1 exactly one, and every \(y\in H\) satisfies \(y_1\le1\). Thus \(\cs{1257}\) cannot improve every member's payoff from either target. Lemma~\ref{lem:one} gives \(K\subseteq H\), so external stability forces both targets into \(K\).
\end{proof}

\subsection{An outer bound on every stable set}
Define
\begin{equation}\label{eq:D}
 \D=H\setminus\Dom(C\cup\B).
\end{equation}
Lemmas~\ref{lem:one} and \ref{lem:two} imply \(C\cup\B\subseteq K\). Internal stability then yields \(K\subseteq\D\). This lets us reason about an explicit set of imputations without knowing which of its members a stable set would select. For example, every \(B_2\) lies outside the core, yet a point that it dominates must be excluded just as surely as a point dominated by the core.

\newpage
\begin{lemma}[Three exclusions]\label{lem:three}
Let \(y=X(p,q,r;t,u)\in H\), with \(z=t+u\). Each of the following conditions implies \(y\notin\D\).
\begin{align*}
 \text{\rm(a)}&\quad p>0,\quad q>0,\quad z<2,\\
 \text{\rm(b)}&\quad p=0,\quad q>0,\quad r>0,\quad z<1+q,\\
 \text{\rm(c)}&\quad p>0,\quad r>0,\quad z<1+r.
\end{align*}
\end{lemma}
\begin{proof}
In each case we exhibit an imputation \(w\) satisfying
\[
                 w\in C\,\cup\,\B \qquad\text{and}\qquad w\succ y .
\]
Whenever we specify \(z'\) with \(z<z'\le3\), take
\begin{equation}\label{eq:split}
 t'=t+\frac{z'-z}{2},\qquad u'=u+\frac{z'-z}{2}.
\end{equation}
Both players gain strictly, and \(t',u'\le z'\le3<4\).

\hd{(a) A core imputation.}
Choose \(0<\varepsilon<\min\{p,q/2,1\}\) and set
\[
 p'=p-\varepsilon,\qquad q'=\varepsilon,\qquad r'=0,\qquad z'=2+\varepsilon.
\]
Then \(w=X(p',q',r';t',u')\) belongs to \(H\), since \(0<p'\le1\) and \(0<q'<1\le 1+p'\). The differences \(w(S)-v(S)\) for the five coalitions, in the order of the table, are
\[
 0,\quad 1+\varepsilon-p',\quad 1+2\varepsilon-p',
       \quad 1+p',\quad 1+p'.
\]
All are nonnegative, so \(w\in C\). The zero in the first position gives \(w(\cs{1257})=4\). The gains of players 1 and 2 are
\[
 w_1-y_1=\varepsilon>0,\qquad w_2-y_2=q-2\varepsilon>0 .
\]
Together with \eqref{eq:split} these establish \(w\succ_{\cs{1257}}y\).

\hd{(b) A member of the second boundary family.}
To improve player 2's payoff from \(1-q\) to \(1-d\) we need \(d<q\). To raise both auxiliary payoffs while achieving \(t'+u'=1+d\) we need \(d>z-1\). Since \(p=0\) gives \(q\le1\), the hypotheses allow the choice
\[
            \max\{0,z-1\}<d<q\le1,\qquad z'=1+d .
\]
For \(w=B_2(d;t',u')\), we have \(w_2=1-d>1-q=y_2\) and \(w_3=1>1-r=y_3\). Also \(w(\cs{2357})=(1-d)+1+(1+d)=3\), giving \(w\succ_{\cs{2357}}y\).

\hd{(c) A member of the third boundary family.}
Since \(r>0\) and \(z-1<r\), choose \(\max\{0,z-1\}<d<r\le1\) and put \(z'=1+d\). For \(w=B_3(d;t',u')\), we have \(w_1=1>1-p=y_1\) and \(w_3=1-d>1-r=y_3\). Here \(w(\cs{1357})=1+(1-d)+(1+d)=3\), so \(w\succ_{\cs{1357}}y\). In both (b) and (c), \(w\) belongs to \(\B\) by construction. The claim now follows from \eqref{eq:D}.
\end{proof}

\newpage
\section{Dominance on three families}\label{sec:class}
Let \(\Delta=\{(t,u)\in\R^2_{\ge0}:t+u<1\}\). For \(0<a\le1\) and \((t,u)\in\Delta\), define
\begin{align*}
 E_1(a;t,u)&=X(a,0,0;t,u),\\
 E_2(a;t,u)&=X(0,a,0;t,u),\\
 E_3(a;t,u)&=X(0,0,a;t,u).
\end{align*}
Write \(\E_i\) for the range of \(E_i\), put \(\E=\bigcup_{i=1}^3\E_i\), and read family indices modulo three. The table below highlights the coordinates that distinguish the families.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Imputation & 1 & 2 & 3 & 4 & 9\\
\midrule
\(E_1(a;t,u)\) & \(1-a\)&\(1+a\)&1&0&0\\
\(E_2(a;t,u)\) & 1&\(1-a\)&1&0&\(a\)\\
\(E_3(a;t,u)\) & 1&1&\(1-a\)&\(a\)&0\\
\(X(P,Q,R;t',u')\) & \(1-P\)&\(1+P-Q\)&\(1-R\)&\(R\)&\(Q\)\\
\bottomrule
\end{tabular}
\end{center}
We restrict the \emph{target} of dominance to \(\E\). The prospective dominator ranges over all of \(\D\). In particular, the proof does not require that the three families exhaust \(\D\) or that every member of a stable set lie in \(\E\).

\begin{lemma}[Classification of dominators]\label{lem:four}
Fix \(i\in\{1,2,3\}\) and \(x=E_i(a;t,u)\). For \(i=3\), we use \(E_4=E_1\) and \(\E_4=\E_1\). For every \(y\in\D\),
\begin{equation}\label{eq:classification}
 y\succ x\quad\Longleftrightarrow\quad
 \begin{gathered}
 y=E_{i+1}(b;t',u')\ \text{for some }b,t',u'\text{ with}\\
 t'>t,\qquad u'>u,\qquad 0<b\le1-t'-u'.
 \end{gathered}
\end{equation}
The right-hand side implies dominance even without the assumption \(y\in\D\).
\end{lemma}
\begin{proof}
\textit{Necessity.} Suppose \(y\in\D\) dominates \(x\). Since \(\D\subseteq H\), write \(y=X(P,Q,R;t',u')\) and \(Z=t'+u'\). Every possible witnessing coalition includes players 5 and 7. Hence \(t'>t\) and \(u'>u\). We examine all five coalitions in turn.

\hd{Coalitions \(\cs{1257}\) and \(\cs{1357}\).}
If \(i=2\) or \(3\), player 1 already receives one, the maximum on \(H\). If \(i=1\), then \(x_1+x_2=2\), whereas \(y_1+y_2=2-Q\le2\). Thus coalition \(\cs{1257}\) cannot improve both payoffs in any of the three cases. For \(\cs{1357}\), at least one of \(x_1,x_3\) equals one in every row for a target. Neither coordinate can exceed one on \(H\). This rules out both coalitions.

\hd{Coalition \(\cs{1579}\).}
Improving player 1 requires \(i=1\). Player 9 then receives zero at \(x\), so \(Q>0\). Feasibility gives
\[
          1-P+Q+Z\le2,\qquad Z\le1+P-Q<2,
\]
where the strict inequality uses \(P\le1\) and \(Q>0\).
If \(P>0\), Lemma~\ref{lem:three}(a) excludes \(y\) from \(\D\). Thus \(P=0\).

\newpage
\noindent
It follows that \(Z\le1-Q<1+Q\). If \(R>0\), Lemma~\ref{lem:three}(b) now applies. Hence \(R=0\), and we obtain
\[
            i=1,\qquad y=E_2(Q;t',u'),\qquad 0<Q\le1-Z.
\]

\hd{Coalition \(\cs{2457}\).}
Here it is useful to determine the form of \(y\) before identifying the target family. Improvement requires \(R=y_4>x_4\ge0\) and \(y_2>x_2\ge0\). Since \(y_2+R+Z\le2\), both strict inequalities give \(Z<2\).

Suppose \(P>0\). Lemma~\ref{lem:three}(a) forces \(Q=0\), since \(Z<2\). Feasibility would then require
\[
                 1+P+R+Z\le2,\qquad Z\le1-P-R<1+R.
\]
As \(P,R>0\), this contradicts Lemma~\ref{lem:three}(c). Therefore \(P=0\). Substituting into the same feasibility inequality gives
\[
                    Z\le1+Q-R<1+Q.
\]
Now \(Q>0\) would contradict Lemma~\ref{lem:three}(b), so \(Q=0\). We have \(y_2=1\). Among the three targets, only \(E_2\) gives player 2 strictly less than one. Finally \(1+R+Z\le2\), whence
\[
            i=2,\qquad y=E_3(R;t',u'),\qquad 0<R\le1-Z .
\]

\hd{Coalition \(\cs{2357}\).}
Improvement of player 3 requires \(i=3\). Then \(x_2=1\), so \(1+P-Q>1\), or \(P>Q\ge0\). The coalition's budget gives
\[
 (1+P-Q)+(1-R)+Z\le3,\qquad Z\le1-P+Q+R<1+R\le2.
\]
We have \(P>0\) and \(Z<2\), so Lemma~\ref{lem:three}(a) forces \(Q=0\). Since \(Z<1+R\), part (c) also forces \(R=0\). Thus
\[
            i=3,\qquad y=E_1(P;t',u'),\qquad 0<P\le1-Z.
\]
In each case positivity of the surviving parameter implies \(Z<1\), as the definition of the next family requires.

\medskip
\noindent\textit{Sufficiency.}
Take \(y=E_{i+1}(b;t',u')\) as on the right of \eqref{eq:classification}. Players 5 and 7 gain strictly. The table gives the remaining two members' payoffs in the order shown and the full coalition budget.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
\(i\)&\(S\)&Members& Payoffs at \(x\) and \(y\)&\(y(S)\le v(S)\)\\
\midrule
1&\(\cs{1579}\)&1, 9&\((1-a,0)\to(1,b)\)&\(1+b+Z\le2\)\\
2&\(\cs{2457}\)&2, 4&\((1-a,0)\to(1,b)\)&\(1+b+Z\le2\)\\
3&\(\cs{2357}\)&2, 3&\((1,1-a)\to(1+b,1)\)&\(2+b+Z\le3\)\\
\bottomrule
\end{tabular}
\end{center}
Every gain is strict because \(a,b>0\). Each budget inequality follows from \(b+Z\le1\). This proves \eqref{eq:dom} directly in all three cases.
\end{proof}

\newpage
\section{Why stability is impossible}\label{sec:end}
Suppose \(K\) is stable. As \(K\subseteq\D\), Lemma~\ref{lem:four} applies to every prospective dominator in \(K\). In particular, if \(x\in\E\setminus K\), external stability supplies a dominator in \(K\cap\E\). Thus \(K\cap\E\) would itself be stable for the relation restricted to \(\E\). The following argument shows why this is impossible.

\hd{Step 1. Fix one member of one family.}
Consider \(a_*=E_1(1;0,0)\). If \(a_*\in K\), take \(x_0=a_*\). Otherwise external stability gives \(x_0\in K\) dominating \(a_*\), and Lemma~\ref{lem:four} puts \(x_0\) in \(\E_2\). In either case there is an index \(i\) and a point
\[
                      x_0=E_i(a_0;t_0,u_0)\in K .
\]
We need only this one index. Keep it fixed. Define
\[
           U=\{(t,u)\in\Delta:t>t_0,\ u>u_0\}.
\]
There is room to increase both coordinates. In fact, for any \((t,u)\in\Delta\), set
\begin{equation}\label{eq:later}
 d=\frac{1-t-u}{4},\qquad (t',u')=(t+d,u+d),\qquad b=2d .
\end{equation}
Then \(d>0\), \(b+t'+u'=1\), and \((t',u')\in\Delta\). Applied at \((t_0,u_0)\), this proves \(U\ne\varnothing\). Applied at any point of \(U\), it gives another point of \(U\).

\hd{Step 2. Every point of family \(i\) over \(U\) belongs to \(K\).}
Take any \(0<a\le1\) and \((t,u)\in U\). If \(E_i(a;t,u)\notin K\), some \(y\in K\) dominates it. By \eqref{eq:classification}, \(y=E_{i+1}(b;t',u')\) with
\[
               t'>t>t_0,\qquad u'>u>u_0,\qquad 0<b\le1-t'-u'.
\]
The same \(y\) therefore dominates \(x_0\). This is where it matters that the target's parameter \(a\) does not enter the right-hand side of \eqref{eq:classification}. Both \(x_0\) and \(y\) belong to \(K\), a contradiction.

\hd{Step 3. Every point of family \(i-1\) over \(U\) lies outside \(K\).}
For any such point \(E_{i-1}(a;t,u)\), choose \(b,t',u'\) by \eqref{eq:later}. Step 2 puts \(E_i(b;t',u')\) in \(K\), and the sufficiency part of Lemma~\ref{lem:four} shows that it dominates the chosen point. Internal stability proves the claim.

\hd{Step 4. Family \(i+1\) yields a contradiction.}
If a point of family \(i-2\) over \(U\) lay outside \(K\), it would need a dominator in \(K\) from family \(i-1\) with both coordinates strictly larger. Those coordinates would still be in \(U\), contrary to Step 3. Since \(i-2\equiv i+1\pmod 3\), every point of \(\E_{i+1}\) over \(U\) therefore belongs to \(K\). Apply \eqref{eq:later} at \((t_0,u_0)\). The resulting \(E_{i+1}(b;t',u')\) belongs to \(K\) and dominates \(x_0\in K\). This contradicts internal stability and proves nonexistence for \(v\).

\newpage
\linespread{1}\selectfont
\setlength{\parskip}{1pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\section{Passing to a superadditive game}\label{sec:cover}
The function \(v\) in Section~\ref{sec:game} is not superadditive. For example,
\(v(\cs{34})+v(\cs{56})=5\) while \(v(\cs{3456})=0\). We now give the superadditive game in Theorem~\ref{thm} and check that taking the cover preserves the entire dominance relation.

\begin{proof}[Proof of Theorem~\ref{thm}]
For nonempty \(S\subseteq N\), write \(\Pi(S)\) for all partitions of \(S\) into nonempty blocks. Define
\[
 \vv(\varnothing)=0,\qquad
 \vv(S)=\max_{\pi\in\Pi(S)}\sum_{T\in\pi}v(T)
                 \quad(S\ne\varnothing).
\]
For disjoint nonempty \(S,S'\), the union of maximizing partitions of \(S\) and \(S'\) is a partition of \(S\cup S'\). It follows that
\(\vv(S\cup S')\ge\vv(S)+\vv(S')\). The case of an empty set is immediate. Also \(\vv\ge v\) by the one-block partition, and the singleton values agree.

\hd{The imputation set and the core.}
Take \(c\in C\), which exists by Lemma~\ref{lem:one}. For every nonempty \(S\) and every \(\pi\in\Pi(S)\),
\[
             \sum_{T\in\pi}v(T)\le \sum_{T\in\pi}c(T)=c(S).
\]
In particular \(11=v(N)\le \vv(N)\le c(N)=11\). Thus the grand coalition's worth and every individual rationality bound remain unchanged, giving \(I(\vv)=I(v)\). Maximizing the displayed inequality over partitions shows \(c(S)\ge\vv(S)\) for every \(S\). Hence \(C(v)\subseteq C(\vv)\). The reverse inclusion follows from \(\vv\ge v\), so the new game has the same nonempty core.

\hd{The dominance relation.}
Fix any \(x,y\) in the common imputation set. If \(y\succ_v x\), the same witnessing coalition works under \(\vv\). Conversely, suppose \(y\) dominates \(x\) through \(S\) under \(\vv\). Choose a partition \(\pi^*\) attaining \(\vv(S)\). Then
\[
       \sum_{T\in\pi^*}y(T)=y(S)\le\vv(S)=\sum_{T\in\pi^*}v(T).
\]
There must be a block \(T\in\pi^*\) with \(y(T)\le v(T)\), since strict inequality in the opposite direction on every block would reverse the inequality of the sums. Every member of \(T\subseteq S\) gains strictly. Thus \(T\) witnesses \(y\succ_v x\), even if \(S\) itself does not.

The stable-set condition \eqref{eq:stable} depends only on the imputation set and the binary dominance relation. Both agree for \(v\) and \(\vv\). Section~\ref{sec:end} therefore rules out a stable set for \(\vv\), completing the proof.
\end{proof}

\noindent Dividing every worth and payoff by 11 gives a normalized example with zero singleton worths and grand-coalition worth one.

\medskip
\let\section\subsection

\end{document}